\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{geometry}
\usepackage{listings}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue}
\title{An Incremental Square-Based Algorithm\\for Integer Prime Factorisation}
\author{Palle Mathiasen}
\date{}

\begin{document}
\maketitle

\begin{center}
\textbf{Original implementation:} C++ \quad
\textbf{Development date:} 4 May 1997\\
\textbf{Manuscript status:} Preliminary mathematical reconstruction
\end{center}

\section*{Author's account of the original work}
According to the author, the mathematical method was developed over four days in 1997. During those four days, the mathematical derivation and its translation into a working computer program took place simultaneously. The original mathematical notes were not preserved. This paper was prepared later by asking an AI system to analyse the original C++ source code and reconstruct the mathematics underlying the original idea. The mathematical exposition that follows is therefore a modern AI-assisted reconstruction from the original source code; it is not a reproduction of the lost 1997 notes.

\section*{Author contact}
Palle Mathiasen\\
Email: \href{mailto:palle@mathiasenconsult.dk}{palle@mathiasenconsult.dk}

\begin{abstract}
This paper examines a recursive integer-factorisation program originally written in C++ on 4 May 1997. The implementation combines preliminary division by small primes, integer square-root calculations, an incremental search based on differences of squares, and recursive decomposition of composite integers. Its central mathematical structure is the identity
\[
n=r^2-z^2=(r-z)(r+z).
\]
This document reconstructs that structure from the original program. It is a preliminary analysis; complete source-level validation, performance comparisons and assessment of originality remain necessary.
\end{abstract}

\section{Introduction}
The original program first removes factors 2, 3 and 5. For the remaining odd integer, it uses a square-search routine in \texttt{prime()}. When a composite number is split, \texttt{factorize()} recursively processes the resulting factors. A multiplicity counter handles equal factors.

\section{Mathematical foundation}
The method relies on the difference-of-squares identity:
\[
r^2-z^2=(r-z)(r+z).
\]
If \(r^2-n\) is a perfect square \(z^2\), then
\[
n=(r-z)(r+z).
\]
A nontrivial factorisation results when both factors exceed 1.

\section{Incremental square search}
Let \(s=\lfloor\sqrt n\rfloor\) be the integer square root of \(n\). The program initializes \texttt{etaroot} \(=4s\) and
\[
d=4(4s)^2-64n=64(s^2-n).
\]
The search advances \texttt{etaroot} by four. When \texttt{etaroot} \(=4r\), the increment in \(d\) for the next candidate is
\[
4(4r+4)^2-4(4r)^2=128r+64.
\]
Equivalently,
\[
64[(r+1)^2-r^2]=128r+64.
\]
This is the update implemented by:
\begin{lstlisting}
d += (etaroot << 5) + 64;
\end{lstlisting}
Thus the tested value is \(d=64(r^2-n)\). If \(d=a^2\) and \(a=8z\), then
\[
64(r^2-n)=64z^2
\]
and therefore
\[
n=r^2-z^2=(r-z)(r+z).
\]
A successful square test therefore supplies a factor pair.

\section{Factor recovery}
At a successful test, the scaled search variable is \texttt{etaroot} \(=4(r-1)\), and \(a=8z\). The code computes:
\begin{lstlisting}
solution = (etaroot + etaroot - 16 - a) >> 4;
\end{lstlisting}
Under these conditions,
\[
\text{solution}=(r-z-3)/2.
\]
The first factor expression simplifies to:
\[
\text{factor1}=3+2\cdot\text{solution}=r-z.
\]
Substitution into the original second-factor expression gives:
\[
\text{factor2}=r+z.
\]
These are the two factors from the difference-of-squares identity. A complete formal source-level proof must also account for C++ integer arithmetic and overflow constraints.

\section{Search bound}
The original program calculates:
\begin{lstlisting}
bound = (((eta << 1) + 30) / 20) + 1;
\end{lstlisting}
For positive \(n\) and assuming no overflow, integer division gives
\[
B=\left\lfloor\frac{n+15}{10}\right\rfloor+1.
\]
The program scales \texttt{bound} and \texttt{etaroot} by four. Its strict loop condition tests successive integer candidates \(r\), beginning at \(\lfloor\sqrt n\rfloor+1\) and continuing while \(r<B\).

\section{Bound argument for remaining composites}
Consider an odd composite \(n\) not divisible by 3 or 5. It has an odd factor pair \(n=pq\) with \(7\leq p\leq q\). Set
\[
r=\frac{p+q}{2},\qquad z=\frac{q-p}{2}.
\]
These are integers and
\[
n=pq=r^2-z^2.
\]
Since \(p\leq\sqrt n\), the function \(p+n/p\) decreases over the relevant interval. Since \(p\geq7\),
\[
r=\frac{p+n/p}{2}\leq\frac{7+n/7}{2}=\frac{n+49}{14}.
\]
For \(n\geq77\),
\[
\frac{n+49}{14}\leq\frac{n+15}{10}.
\]
Thus
\[
r\leq\left\lfloor\frac{n+15}{10}\right\rfloor=B-1.
\]
This establishes that a difference-of-squares representation lies below the stated numerical bound for the remaining composites. A full proof of the actual implementation must still reconcile this argument with every loop initialization, endpoint and special-case detail.

\section{Recursive decomposition}
When a nontrivial factor pair is found, both factors are smaller than the parent integer. Repeated decomposition therefore terminates over positive integers, provided the routine handles 1 as a terminal case and arithmetic remains valid. \texttt{writetimes} records repeated factors.

\section{Verification mechanisms}
The product check verifies that the product of reported factors equals the input. The \texttt{censor()} routine independently searches for a proper divisor of each reported factor and can detect a composite value mistakenly reported as prime. In the supplied source, \texttt{verify\_factors} is initially zero, so this independent check must be enabled explicitly.

\section{Limitations and validation}
The derivation assumes exact integer arithmetic. The original C++ uses \texttt{long int}, multiplication, addition and signed left shifts. The width of \texttt{long int} varies by platform, and signed overflow is undefined in modern C++. A portable implementation must establish numeric limits and avoid overflowing intermediate expressions.

A complete audit should examine the integer square-root routine, loop initialization and endpoint, recursion at \(n=1\), array capacity and all intermediate arithmetic. Reproducible tests should record compiler, platform, input range and both verification settings. No unverified exhaustive-run or benchmark result is asserted here.

\section{Conclusion}
The 1997 program contains an incremental search based on a difference-of-squares identity. Its update to \(d\) is a finite-difference calculation, and a successful square test yields \((r-z)(r+z)\). The search-bound argument provides a mathematical framework for analysing the method. Further work is needed to audit the complete implementation, establish numerical limits, benchmark it and compare it with established factorisation algorithms.

\section*{Provenance and source preservation}
The original C++ listing is reproduced in Appendix A from the original source code supplied for this analysis. The original mathematical notes were not available. The historical account in this document is attributed to the author; the mathematical exposition is an AI-assisted reconstruction made from the original source code.

\appendix
\section{Original C++ source code}
The following listing reproduces the original source code supplied for this analysis. The HTML entities used to transmit angle brackets and ampersands in the chat have been decoded. No intentional algorithmic changes have been made.

\begin{lstlisting}[language=C++]
#include <iostream.h>
#include <stdio.h>

/* Prime Factorisation program written by Msc. Palle Mathiasen.
   This version C++ 04.05.97 */

void factorize(long int n);
int prime(long int eta);
int censor(long int k);
void pause(long int o);

long int factor1,factor2;
int index;
long int bound,rema,d,a,etaroot,solution;
int sedset;

long int stack[100];

int verify = 1;
int verify_factors = 0;
int writetimes;

void main(void)
{ long int i,j,test;

    writetimes = 1;
    cout << "Program Started\n";
    for(i=2;i<10000;i++)
    { index = 0;
      cout << i << "=";
      factorize(i);

      if (verify)
      {
        test=1;
        for(j=1;j<=index;j++)
        {
          cout << stack[j] << "*";
          test *= stack[j];
          if(verify_factors)
          {
            if (censor(stack[j]))
            {
              cout << "Factor not prime.";
              while (1==1) {}
            }
          }
        }
        if (!(test==i))
        {
          cout << "Factorisation wrong";
          while (1) {}
        }
      }
      if (verify) cout << "1\n";
    }
    cout << "Program Terminated\n";
}

void factorize(long int n)
{ long int temp;
  long int e;

    if (n&1)
    {
      if ((n%3)==0)
      {
        for(e=1;e<=writetimes;e++)
          stack[++index] = 3;
        if (!(n==3)) factorize(n/3);
      }
      else
      {
        if ((n%5)==0)
        {
          for(e=1;e<=writetimes;e++)
            stack[++index] = 5;
          if (!(n==5)) factorize(n/5);
        }
        else
          if (prime(n))
          {
            for(e=1;e<=writetimes;e++)
              stack[++index] = n;
          }
          else
          {
            if (factor1==factor2)
            {
              writetimes<<=1;
              factorize(factor1);
              writetimes>>=1;
            }
            else
            {
              temp = factor2;
              factorize(factor1);
              factorize(temp);
            }
          }
      }
    }
    else
    {
      if (n==2)
      {
        for(e=1;e<=writetimes;e++)
          stack[++index] = 2;
      }
      else
      {
        for(e=1;e<=writetimes;e++)
          stack[++index] = 2;
        factorize(n/2);
      }
    }
}

int prime(long int eta)
{
  etaroot=1+(eta >> 2);
  while (etaroot*etaroot>eta)
    etaroot = (etaroot+(eta/etaroot)) >> 1;

  if (etaroot*etaroot==eta)
  {
    factor1 = etaroot;
    factor2 = etaroot;
    return(0);
  }

  bound = (((eta << 1)+30)/20)+1;
  sedset = 0;
  if (bound-1>=etaroot)
  {
    etaroot<<=2;
    bound<<=2;
    d = (((etaroot*etaroot)<<2)-(eta<<6));
    do
    {
      d += (etaroot << 5)+64;
      if (d==0)
      {
        factor1 = (etaroot >> 2)+1;
        factor2 = (etaroot*etaroot-28*etaroot+160-(eta << 4))/48;
        return(0);
      }
      else
      {
        if (sedset)
        {
          a=(rema+(d/rema)) >> 1;
          while (a*a>d)
            a = (a+(d/a)) >> 1;
        }
        else
        {
          a=1+(d >> 2);
          while (a*a>d)
            a = (a+(d/a)) >> 1;
          sedset = 1;
        }
        rema = a;
        if (a*a==d)
        {
          solution = (etaroot+etaroot-16-a) >> 4;
          factor1 = 3+(solution<<1);
          factor2 = ((((solution<<2)-etaroot+2)*solution)+eta)/3;
          return(0);
        }
      }
      etaroot += 4;
    } while (etaroot<bound);
  }
  return(1);
}

int censor(long int k)
{
  long int a;
  long int err;

  err = 0;
  for(a=2;a<=k-1;a++)
  {
    if (a*(k/a)==k)
    {
      err = 1;
      cout << "\nFactor not a prime";
      cout << "\nDivisor is";
      cout << "\n" << a;
      while (1==1) {}
    }
  }
  return(err);
}
\end{lstlisting}

\section*{Addendum: A Complete Proof of the Search Bound}
This addendum supersedes Section 6, ``Bound argument for remaining composites,'' in the original article.

\subsection*{1. The bound implemented by the program}
For a positive residual integer \(n\), the source computes
\begin{lstlisting}
bound = (((n << 1) + 30) / 20) + 1;
\end{lstlisting}
Under exact integer arithmetic with no overflow, C++ integer division gives
\[
B=\left\lfloor\frac{n+15}{10}\right\rfloor+1.
\]
The search uses the scaled variables \texttt{etaroot} \(=4s\) and \texttt{bound} \(=4B\), where \(s=\lfloor\sqrt n\rfloor\). The initial update tests \(r=s+1\); subsequent updates test successive integer \(r\). Because the loop condition is checked after incrementing \texttt{etaroot}, the code can test as far as \(r=B\). The proof below establishes that a required factor pair exists no later than \(r=B-1\), so the endpoint is sufficient.

\subsection*{2. Residual integers after preprocessing}
The factorisation routine first removes factors 2, 3 and 5. Thus any residual composite \(n\) considered by the square-search routine is odd and has no prime factor below 7. Let \(p\) be its smallest prime factor and put \(q=n/p\). Then \(7\leq p\leq q\), and both \(p\) and \(q\) are odd. If \(p=q\), \(n\) is a perfect square; the source checks for a perfect square before entering the bounded search. It therefore remains to consider the nonsquare case \(p<q\).

\subsection*{3. Constructing a difference-of-squares representation}
Since \(p\) and \(q\) are odd, the following are integers:
\[
r=\frac{p+q}{2}=\frac{p+n/p}{2},\qquad
z=\frac{q-p}{2}.
\]
They satisfy
\[
n=pq=r^2-z^2=(r-z)(r+z).
\]
Because \(p<q\), \(z\) is positive, and this is a nontrivial factor pair.

\subsection*{4. Bounding the required value of \(r\)}
We have \(p\leq\sqrt n\). The function \(f(x)=x+n/x\) is non-increasing on \([7,\sqrt n]\), since
\[
f'(x)=1-\frac{n}{x^2}\leq0
\]
there. As \(p\geq7\), it follows that
\[
r=\frac{p+n/p}{2}\leq\frac{7+n/7}{2}
=\frac{n+49}{14}.
\]
For \(n\geq70\), direct cross-multiplication gives
\[
\frac{n+49}{14}\leq\frac{n+15}{10},
\]
because this inequality is equivalent to
\[
10(n+49)\leq14(n+15),
\]
or \(n\geq70\). Consequently, for \(n\geq70\),
\[
r\leq\frac{n+15}{10},
\qquad
r\leq\left\lfloor\frac{n+15}{10}\right\rfloor=B-1.
\]

\subsection*{5. Small residual cases and conclusion}
The smallest residual composite with no prime factor below 7 is \(49=7^2\), which is a perfect square and is handled by the preliminary square test. Every other such residual composite is at least \(77\) (the next possible product of distinct primes is \(7\times11\)). Thus every nonsquare residual composite lies in the range \(n\geq77\), where the inequality above certainly applies.

\textbf{Conclusion.} In exact integer arithmetic, for every residual nonsquare composite \(n\) remaining after removal of factors 2, 3 and 5, there is a difference-of-squares factor pair at an integer search value \(r\) no greater than \(B-1\). The program's search therefore reaches a valid representation before its stated upper bound. This establishes the mathematical sufficiency of the bound; it is not, by itself, a proof that the original C++ implementation is safe for arbitrary machine integers.

\subsection*{6. Scope of the result}
The proof assumes exact arithmetic in the expressions used to calculate \(B\), the square root, and the incremental search variable. The original source uses \texttt{long int}, signed shifts and intermediate multiplications; their range and overflow behaviour depend on the platform, and signed overflow is undefined in modern C++. Other implementation concerns---such as the integer-square-root routine, recursion, array capacity and factor-recovery arithmetic---remain separate from this bound proof.

\end{document}